\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Common answers and robust reconstruction}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Common Answers and Local Obstructions in Robust Reconstruction},
  pdfkeywords={common answers, Helly number, adversarial errors, adaptive queries, integer packing}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\CC}{\mathcal C}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb Z_{\ge 0}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Bad}{\mathcal B}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Common Answers and Local Obstructions\\in Robust Reconstruction}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
An observer queries one coordinate of an unknown tuple at a time.
Each value permits a set of honest reports and a set of correct
answers. At most $e$ reports in the entire experiment may be false.
We determine the optimal worst-case number of calls for both fixed
and adaptive deterministic strategies. The key quantities are the
length of a single-coordinate record that still prevents a common
answer and the largest number of its entries that one value can
explain honestly. Querying an unresolved coordinate with the smallest
such honest count is optimal. For $n$ coordinates, adaptation saves at
most $(n-1)e$ calls whenever the costs are finite. Suppose that no
answer works for every value and every failure of intersection is
witnessed by at most $h$ answer sets. If the fixed cost attains
$n(he+1)$, a single intersection test decides whether the saving is
zero or $(n-1)e$. This applies in particular when the honest reports
are exactly the acceptable answers and $h$ is least possible.
For all translates of a convex body in finite dimensions there is no
saving. We also derive bounds for a finite menu of tests.
\end{abstract}



\section{Introduction}
Suppose a sensor reads one of $n$ unknown real numbers. An honest
reading is within one unit of the chosen number. The observer needs
an estimate with that same accuracy for every number. One reading
anywhere in the experiment may be arbitrary. Reading each number
three times and taking medians works. Can an observer who decides
where to measure next get by with fewer than $3n$ readings?

The answer is no. Consider a record that alternates between $-1$ and
$1$ on each coordinate, starting with $-1$. If the true numbers are all
zero, every report is honest. After at most two readings on a coordinate,
both $-2$ and $2$ are still possible values there. Each alternative can
use the single alteration while all other coordinates stay at zero.
The two alternatives admit no common estimate.

If the same sensor instead returns an exact bit on each honest call and
we must recover every bit, the optimal count is $2n+1$ \cite{dgw}. In both
examples an incompatible pair of possible values witnesses failure and a
single coordinate costs three calls. The difference lies in whether
the reports keeping that pair possible can all be honest for some
other value. This paper determines the cost of that distinction for
general report and answer sets.

\lead{Reading guide}
Theorem~\ref{thm:product} gives the optimal strategy. For a test using
only small conflicts, see Theorem~\ref{thm:two}. Theorem~\ref{thm:translate}
explains the sensor example, and Example~\ref{ex:switch} shows how
finishing one coordinate at a time can waste calls.

\newpage
\subsection{The problem and the main formula}
Let $X,Y,Z$ be nonempty sets. To $x\in X$ assign nonempty sets
$H(x)\subseteq Y$ of honest reports and $A(x)\subseteq Z$ of acceptable
answers. Every tuple in $X^n$ is possible. Each call selects an index
$i\in\{1,\ldots,n\}$ and receives a report $y\in Y$. For the true tuple $(x_1,\ldots,x_n)$
at most $e$ of the calls may have $y\notin H(x_i)$. Reports in $H(x_i)$
are otherwise unrestricted. The output must lie in
$\prod_{i=1}^n A(x_i)$. We assume $n\ge1$ and $e\ge0$ are integers.

Write $F_n(e)$ for the minimum number of calls in a fixed list and
$Q_n(e)$ for the minimum worst-case number in a deterministic adaptive
strategy. We charge one per call, allow repetitions, and impose no
computability requirement on queries or outputs. A missing uniform
finite bound gives value $+\infty$. If $\bigcap_{x\in X}A(x)$ is nonempty,
both costs vanish. We exclude this trivial case unless stated otherwise.

Call a set of values \emph{compatible} if their acceptable answer sets
intersect. An incompatible set is a \emph{conflict}.
For a finite word $w$ of reports on one coordinate let
\[
 \ell_x(w)=\#\{j:w_j\notin H(x)\},\qquad
 m(w)=\min_{x\in X}\ell_x(w),\qquad k(w)=|w|-m(w).
\]
Thus $k(w)$ is the largest number of positions that one value can
explain honestly. The candidates at budget $b$ are
$V_b(w)=\{x:\ell_x(w)\le b\}$. Call the word \emph{bad at budget $b$} if
these candidates have no common acceptable answer. Denote the family
of such words by $\Bad_b$. The empty intersection of answer sets is
taken to be $Z$, so a bad word is feasible. The empty word is bad
for every nontrivial task. Write $B_e=\sup_{w\in\Bad_e}|w|$.

A transcript records the index and report of each call. It is
\emph{feasible} if at least one tuple can produce it within budget.
Given a feasible transcript, a coordinate is
\emph{unresolved} when the values it takes among all feasible tuples
form a conflict. In particular, assessing one coordinate must take
account of the errors already forced by the other coordinates.

\begin{theorem}[From one coordinate to a tuple]\label{thm:product}
For every nontrivial task, with arbitrary candidate, report and answer
sets, one has
\begin{align}
 F_n(e)&=n\left(1+\sup_{w\in\Bad_e}|w|\right),\label{eq:fixed}\\
 Q_n(e)&=n+\sup_{w\in\Bad_e}\bigl(|w|+(n-1)k(w)\bigr).
 \label{eq:adaptive}
\end{align}
Whenever the second value is finite, an optimal strategy chooses,
at each step, an unresolved coordinate minimizing $k(w_i)$ for its
local record $w_i$. Ties are arbitrary. Stop as soon as none is
unresolved and choose a common answer at each coordinate.
\end{theorem}

The formula uses one local record even though the strategy can
interleave the coordinates without restriction. The term $|w|$ counts
how long uncertainty can last on the last coordinate. The term
$(n-1)k(w)$ measures how much of the same uncertainty can be maintained
on the other coordinates without charging any errors there.

\subsection{Prior work and scope of the results}

\lead{Querying bits in the presence of lies}
Dhagat, G\'acs and Winkler \cite[Theorems~2 and~4]{dgw} solved the
bit problem in the introduction for every error budget. Setting the
number of possibilities to $2^n$ and the allowed number of lies to $e$
in their bounds gives
\[
          F_n(e)=n(2e+1),\qquad Q_n(e)=n(e+1)+e .
\]
Their lower bound delays the lies until one bit remains undecided.
Section~\ref{sec:proof} adapts this idea to a record whose honest part
can contain many different symbols. In particular, the adversary must
keep several possible values with no common answer, even when no
pair of them alone rules out a common answer.

\lead{Relations and common answers}
Jain, Klauck and Santha \cite{jks} prove an exact deterministic direct
sum theorem for relations with truthful bit queries. Here the same
budget is available to different coordinates, and multiplying the
one-coordinate optimum by $n$ gives the fixed cost but can overestimate
the adaptive cost. With many-valued decisions, a boundary subtable
is a minimal collection of rows with no common decision
\cite[Sec.~II]{azad}. Javdani et al.~\cite[p.~431]{jav} allow overlapping
decision regions. Li \cite[Sec.~III-A]{li} represents allowed
source--reconstruction pairs by the sets that can remain confusable.
List decoding \cite{list} provides another example. If the answers are lists
of at most $L$ values ($L\ge1$) and must contain the truth, the minimal conflicts
are precisely the sets of $L+1$ values.

\lead{Helly bounds}
In convex consensus, Vaidya and Garg \cite[Lemma~1]{vg} consider
the intersection of the convex hulls left after deleting $e$ reports
in Euclidean space. Constantinescu et al.~\cite[Definition~12 and
Lemma~15]{convex} derive a safe region using the Helly number in
abstract convexity spaces. These deletion arguments are closely
related to the single-coordinate upper bound $he+1$ below.
Sections~\ref{sec:helly} and~\ref{sec:geometry} determine when this
bound is attained and how much adaptation can save across coordinates.
Section~\ref{sec:packing} computes the costs by integer packing. For
several observation types, Section~\ref{sec:menu} compares the discrete
and divisible versions of the game.

\section{Proof of the product formula}\label{sec:proof}
\subsection{Feasibility and stopping}
Fix a deterministic strategy. Let $w_i$ collect the reports at $i$ in
their order of occurrence along a transcript of this strategy.

\begin{lemma}[Projections of the feasible tuples]\label{lem:projection}
The transcript is feasible precisely when $\sum_i m(w_i)\le e$.
For a feasible transcript its projection onto coordinate $i$ is
\begin{equation}\label{eq:projection}
                  V_{e-p_i}(w_i),\qquad p_i=\sum_{j\ne i}m(w_j).
\end{equation}
A correct common output exists exactly when every projection is
compatible.
\end{lemma}
\begin{proof}
A tuple can produce the transcript exactly when
$\sum_i\ell_{x_i}(w_i)\le e$. Indeed, along this transcript the preceding
reports already determine which coordinate the strategy selects next.
Every minimum is attained since the losses are nonnegative integers
bounded by the respective word lengths. Minimizing in all coordinates,
or in all but one, proves the first two assertions. A common output
must be acceptable on each projection. Conversely, one choice for each
projection gives an output valid on the entire feasible set.
\end{proof}

For example, suppose that one false bit is allowed in total and that
two bits have local records $(0,1)$ and $(1)$. The first record already
requires one error. The second bit is therefore resolved as $1$ even
though its single reading would be inconclusive in isolation.

Projections shrink as a transcript grows, so resolved coordinates stay
resolved. This does not require the set of feasible tuples itself to be a
Cartesian product. Both $m(w)$ and $k(w)$ are nondecreasing under
extension and increase by at most one per letter. At a fixed budget,
every subword of a bad word is bad and every permutation preserves
badness.

\subsection{The fixed cost and the adaptive lower bound}
\begin{proof}[Proof of Theorem~\ref{thm:product}, lower bounds and fixed design]
If $B_e$ is finite, reading every
coordinate $B_e+1$ times suffices by Lemma~\ref{lem:projection}.
If a fixed list reads some coordinate at most $B_e$ times, give a bad
word of that length there and answer honestly elsewhere. Such a word
exists by deleting letters, also when $B_e$ is infinite. The corresponding
projection is incompatible. This proves~\eqref{eq:fixed}.

\Needspace{12\baselineskip}
For the adaptive lower bound we generalize the last-bit argument
of \cite[Theorem~4]{dgw}. Fix any $w\in\Bad_e$ and choose $x_*$ with
$\ell_{x_*}(w)=m(w)$. Reorder $w=uv$ so that the $k=k(w)$ letters of $u$
are honest for $x_*$ and every letter of $v$ costs an error for $x_*$.
Play the following responses independently up to the first $k$ calls
on each coordinate.
\begin{enumerate}[label=(\roman*)]
\item Give the word $u$ on every coordinate, in local order.
On each of the first $n-1$ coordinates to receive a $(k+1)$st call,
give any reports honest for $x_*$ from that call onward.
\item On the last coordinate to be asked for call $k+1$, continue with
$v$. Once $v$ is exhausted, give only honest reports for $x_*$.
\end{enumerate}
The choice of the last coordinate is made when its $(k+1)$st call is
requested. Until then every coordinate with at most $k$ reports still
has a bad local word, with all other coordinates answered honestly.
If $v$ is nonempty, the last coordinate remains unresolved through
its first $|w|$ reports because its local word is a prefix of $uv$
and the remaining coordinates use no errors. If $v$ is empty, its
$(k+1)$st call is already its $(|w|+1)$st. All these responses can be produced by the fixed tuple
$(x_*,\ldots,x_*)$ with at most $m(w)\le e$ alterations. Thus any
winning strategy with a finite bound uses at least
\[
             (n-1)(k+1)+|w|+1=n+|w|+(n-1)k
\]
calls. This includes the cases $v$ empty, $k=0$ and $n=1$.
Taking the supremum gives the claimed lower bound.
\end{proof}

\subsection{An optimal choice of coordinate}
\begin{proof}[Proof of Theorem~\ref{thm:product}, adaptive upper bound]
Run the rule in the theorem, stopping when all projections are compatible.
Consider \emph{any} feasible nonempty prefix of its execution. Let $i$
be the index of its final call, let $w$ be the word at $i$ just before that
call, and let $w_j$ be the final words at the other coordinates.
Put $k=k(w)$ and $p=\sum_{j\ne i}m(w_j)$. Coordinate $i$ was unresolved
before that call, so $w\in\Bad_{e-p}$.

For each $j\ne i$ that was queried, look back to its last call.
Coordinate $i$ was still unresolved then. The rule and monotonicity of
$k$ show that just before this call the honest count at $j$ was at most
$k$. Consequently $k(w_j)\le k+1$, also true for unqueried coordinates.
The length $N$ of the prefix satisfies
\begin{equation}\label{eq:charge}
 N=|w|+1+\sum_{j\ne i}|w_j|
       \le n+|w|+(n-1)k+p .
\end{equation}
Choose a minimizer of $\ell_x(w)$ and append $p$ letters honest for
this minimizer, obtaining $\widetilde w$. Every candidate in $V_{e-p}(w)$
still belongs to $V_e(\widetilde w)$, so $\widetilde w\in\Bad_e$.
The minimum loss is unchanged and $k(\widetilde w)=k+p$. Hence
\[
 |w|+(n-1)k+p\ \le\
 |\widetilde w|+(n-1)k(\widetilde w).
\]
Combining this with \eqref{eq:charge} proves the bound for every prefix.
If the supremum is finite, the rule must therefore terminate within
the stated number of calls. The lower bound already treats an infinite
supremum.
\end{proof}

\subsection{The value of feedback}
Assume $B_e<\infty$. Call a word \emph{honest for a reference value}
if $m(w)=0$. Put
\[
 L_e=\max_{w\in\Bad_e} k(w)
     =\max\{|w|:w\in\Bad_e,\ m(w)=0\},\qquad
 M_e=\max\{m(w):w\in\Bad_e,\ k(w)=L_e\}.
\]
The equality for $L_e$ follows by keeping just the letters honest for a
minimizer. The maxima exist because the pairs $(|w|,k(w))$ range over
finitely many integers even for infinite alphabets.

\begin{corollary}\label{cor:feedback}
For each $n\ge1$,
\[
 0\le F_n(e)-Q_n(e)\le(n-1)e.
\]
For $n>1$ the two costs coincide exactly when some longest bad word is
honest for a reference value. Moreover
\[
 Q_n(e)=n(L_e+1)+M_e\qquad\text{if }n\ge e.
\]
\end{corollary}
\begin{proof}
A bad word of length $B_e$ has $k(w)\ge B_e-e$. Using it in
\eqref{eq:adaptive} gives the savings bound. For $n>1$ the maximum
reaches $nB_e$ inside that formula precisely when both $|w|$ and $k(w)$
equal $B_e$. Finally, its objective is $nk(w)+m(w)$.
A word with $k(w)<L_e$ gives at most $n(L_e-1)+e\le nL_e$ if $n\ge e$.
Maximizing over the remaining words gives the result.
\end{proof}

\lead{A bound for arbitrary query orders}
Consider any rule that queries only unresolved coordinates and stops
as soon as all are resolved. When $B_e<\infty$, every feasible prefix has length at most
\begin{equation}\label{eq:allorders}
              \min\{F_n(e),\,n(L_e+1)+e\}.
\end{equation}
Indeed, before the last call on each queried coordinate $i$ its record
was bad at budget $e$, since it was bad even at the remaining budget.
Thus the final word $w_i$ in the prefix has length at most $B_e+1$
and $k(w_i)\le L_e+1$. These bounds also hold on untouched coordinates.
Sum $|w_i|=k(w_i)+m(w_i)$ and use $\sum_i m(w_i)\le e$. This argument
bounds every prefix, so it proves termination as well.

\section{Minimal conflicts and the two exact costs}\label{sec:helly}
\subsection{When small subfamilies suffice}
Assume every conflict contains a conflicting subset of size at most $h$,
where the \emph{witness number} $h$ is the least such integer. Nontriviality and nonempty answer
sets imply $h\ge2$. Write $\CC$ for the family of inclusion-minimal
conflicts. The assumption implies that $h$ is the maximum size of a
member of $\CC$. For infinite $X$, a bound on the size of
\emph{finite} minimal conflicts alone does not imply the assumption.

For example, $A(j)=[j,\infty)$ for $j=1,2,\ldots$ gives an incompatible
family with no finite conflict. A sufficient condition for reducing
arbitrary intersections to finite ones is that the sets are closed and
each family being tested has a compact member. Indeed, intersecting
with that member allows one to apply the finite intersection property.
For convex subsets of $\RR^d$ the finite part of the test is Helly's
theorem \cite{helly}.

Assume also that for each $y\in Y$ the set
$U_y=\{x:y\in H(x)\}$ is compatible. This condition is necessary for a
finite cost, since otherwise repetitions of $y$ are bad at every length.
It says that each report is inadmissible for at least one member of
every conflict.

\begin{proposition}[A gap in the fixed cost]\label{prop:helly}
Under these hypotheses $B_e\le he$. Consider the condition that some
$S=\{x_1,\ldots,x_h\}\in\CC$ admits reports
\begin{equation}\label{eq:omit}
                  y_i\in\bigcap_{j\ne i}H(x_j)
                  \qquad(1\le i\le h).
\end{equation}
If \eqref{eq:omit} holds then $B_e=he$. Otherwise $B_e\le(h-1)e$.
\end{proposition}
\begin{proof}
Take $w\in\Bad_e$ and $S\in\CC$ contained in $V_e(w)$.
Every report costs at least one error across $S$, so
\begin{equation}\label{eq:budget}
             |w|\le\sum_{x\in S}\ell_x(w)\le |S|e\le he .
\end{equation}
If $|w|>(h-1)e$, then $|S|=h$. For any $x_i\in S$, the other $h-1$
members together miss at most $(h-1)e$ positions. At least one report
is honest for all of them. Choosing such a report for each $i$ gives
\eqref{eq:omit}. Conversely, each $y_i$ in \eqref{eq:omit} must be
dishonest for $x_i$ since $U_{y_i}$ is compatible. Repeating each
$y_i$ exactly $e$ times keeps all of $S$ viable, giving length $he$.
\end{proof}

\subsection{When adaptation saves the full amount}
We call the $y_i$ in \eqref{eq:omit} \emph{omission reports}, since each
omits exactly one member of the conflict from its honest fiber.
The following condition requires a single value $x_*$ for which a
complete set of omission reports is honest.
\begin{equation}\label{eq:anchor}
 \begin{gathered}
 \text{There exist } S\in\CC,\ |S|=h,\ \text{and }x_*\in X
 \text{ such that}\\
 H(x_*)\cap\bigcap_{x\in S\setminus\{u\}}H(x)\ne\varnothing
                        \qquad\text{for every }u\in S .
 \end{gathered}
\end{equation}
The report witnessing the intersection may depend on $u$. The reference
value $x_*$ cannot lie in $S$, as is seen by taking $u=x_*$.

\begin{theorem}[Exact dichotomy at the fixed upper bound]\label{thm:two}
Suppose the witness number $h$ is finite, all $U_y$ are compatible,
and \eqref{eq:omit} holds. Then
\begin{align}
 F_n(e)&=n(he+1),\\
 Q_n(e)&=
 \begin{cases}
 n(he+1),&\text{if \eqref{eq:anchor} holds},\\
 n((h-1)e+1)+e,&\text{otherwise}.
 \end{cases}\label{eq:two}
\end{align}
Thus the saving is either zero or the full $(n-1)e$.
When $Y=Z$ and $H(x)=A(x)$ for every $x$, the two hypotheses
concerning reports hold automatically.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:helly} gives the fixed cost. With a reference as
in \eqref{eq:anchor}, the word of length $he$ in its proof also has
$k(w)=he$. This proves the first case by Theorem~\ref{thm:product}.

If \eqref{eq:anchor} fails then $k(w)\le(h-1)e$ for every $w\in\Bad_e$.
Indeed, keep only the letters honest for a minimizer $x_*$ of the loss.
The retained word is still bad. If its length exceeded $(h-1)e$,
the argument following \eqref{eq:budget} would produce omission
reports from these very letters, all honest for $x_*$. This contradicts
the failure of \eqref{eq:anchor}. On the other hand, in the length-$he$
word built from \eqref{eq:omit}, each member of $S$ accepts exactly
$(h-1)e$ letters. Thus the same word attains both upper bounds in
\eqref{eq:adaptive}, giving the second case.

Finally, if $H=A$, the report $y$ itself is a common answer for $U_y$.
For a size-$h$ minimal conflict, deleting any one member leaves a
compatible set. Its common answer gives the required omission report.
\end{proof}

The formulas agree if $e=0$ or $n=1$. For $e>0$, the fixed cost
attains $n(he+1)$ exactly under \eqref{eq:omit}, by
Proposition~\ref{prop:helly}. Hence the dichotomy applies whenever
this fixed cost is attained, even if the reports and answers differ.

\lead{When the query order does not matter}
Under the hypotheses of Theorem~\ref{thm:two}, every rule covered by
\eqref{eq:allorders} is optimal. In the first case its upper bound
$F_n(e)$ is necessary. In the second case $L_e\le(h-1)e$ by the proof,
so the other term in \eqref{eq:allorders} matches $Q_n(e)$.
Example~\ref{ex:switch} below shows why the choice of coordinate
can matter outside this regime.

\begin{example}[What changes the adaptive cost?]\label{ex:omit}
Let $S=\{1,\ldots,h\}$ and start with $X=Y=Z=S$,
$H(i)=A(i)=S\setminus\{i\}$. The only minimal conflict is $S$.
The omission reports are forced to be $1,\ldots,h$ and there is no
reference. For $h=2$ this is exact bit recovery after relabeling.
Adjoining a candidate $*$ with $H(*)=A(*)=S$ supplies a reference.
The list of minimal conflicts stays $\{S\}$, but the candidate set
has grown.

To keep the candidate set fixed, take $X=Y=S\cup\{*\}$, $Z=S$ and
$A(*)=S$. Keep the original sets for $i\in S$. Compare two choices
of $H(*)$ with $h=3$, $e=2$ and $n=4$ in the table below.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Honest reports for $*$ & Reference exists & Fixed cost & Adaptive cost\\
\midrule
$\{*\}$             & No  & 28 & 22\\
$S\cup\{*\}$        & Yes & 28 & 28\\
\bottomrule
\end{tabular}
\end{center}
The answer sets and the minimal conflicts now agree on the same
ground set. Only the reports available to $*$ differ.
\end{example}

When $H=A$ on a fixed $X$, the minimal conflicts alone do determine
the two costs under the finite witness hypothesis. Indeed,
\eqref{eq:anchor} tests whether each $(S\setminus\{u\})\cup\{x_*\}$
is compatible, which is equivalent to containing no member of $\CC$.
This explains why the fixed-ground-set comparison above varies $H$
separately from $A$.

\subsection{Why finite witnesses matter}
If $H=A$ and finite minimal conflicts have unbounded size, repeating
omission reports on successively larger conflicts shows $B_e=\infty$
for every $e\ge1$. In contrast, even complete knowledge of which
\emph{finite} subsets are compatible can be insufficient when some
conflict has no finite witness.

For example, take $X=Y=Z=\{1,2,\ldots\}$ with $H=A$. In each of the
following two cases every finite family intersects and the full family
has empty intersection.
\begin{itemize}
\item If $A(j)=\{j,j+1,\ldots\}$, the largest report in a feasible word
of length $e+1$ belongs to every surviving answer set. Indeed, each
survivor accepts at least one letter. A word of $e$ copies of $1$ is
bad and honest for $1$, so $F_n(e)=Q_n(e)=n(e+1)$.
\item If $A(j)=X\setminus\{j\}$ and $e\ge1$, every finite word of
distinct reports keeps all values viable. Both costs are infinite.
\end{itemize}

\section{Metric reconstruction and convex translates}\label{sec:geometry}
\subsection{What can be inferred from local error tests?}
Fix a target map $T:X\to Z$ into a metric space, with acceptable
sets the closed balls about $T(x)$ of radius $0\le\delta<\infty$. On any nonempty
feasible set $V$ the infimal error is the enclosing radius
\[
 \rad(T(V))=\inf_{z\in Z}\sup_{x\in V}d(z,T(x)).
\]
Over a collection of feasible records the infimal worst-case error is
the supremum of their radii. Every decoder incurs at least this error,
and when the supremum is finite one may choose, for every record,
a center within the same arbitrary positive slack of its infimum.
At a prescribed tolerance, equality of the infimum with the tolerance
requires checking attainment. A common answer need only achieve
error at most $\delta$. For instance, the set $\{0,1\}\subset\RR$
admits $0$ at tolerance one, whereas its minimizing center is $1/2$.
In $\RR\setminus\{1/2\}$ the same pair has infimal radius $1/2$
and no common answer at that tolerance.

For nonempty $D\subseteq Z$ and an integer $k\ge2$, put $r_k(D)=\sup_{U\subseteq D,\ 1\le|U|\le k}\rad(U)$.
The universal bound $\rad(D)\le 2r_k(D)$ follows from
$\rad(D)\le\operatorname{diam}(D)$ and the triangle inequality on pairs.
No smaller universal factor works at any fixed $k$.

\begin{proposition}[Metric realization]\label{prop:metric}
Any finite family of compatible subsets closed under taking subsets
and containing all singletons can be realized by closed unit balls in
a finite metric space. In particular, the factor two above is sharp.
\end{proposition}
\begin{proof}
Use distinct points $v_i$ for candidates and $c_F$ for maximal compatible
sets $F$. Give $v_i,c_F$ distance one when $i\in F$, and every other
distinct pair distance two. This is a metric. The unit balls about
$v_i$ have a common point on each face, witnessed by the corresponding
$c_F$ for any containing maximal face. For two or more vertices a
common point must be a face point, so the converse holds. This is the
incidence construction of a relation complex \cite{dowker} with its
two distance levels made explicit. For $k+1$ vertices take all proper
subsets as faces. Their radii are at most one and any pair has radius
one, whereas the full set has radius two.
\end{proof}

The following sharp Euclidean estimate is Henk's inequality
\cite{henk}, in the core-radius formulation of Brandenberg and
K\"onig \cite[Prop.~3.6 in the preprint]{bk}. Their index $b-1$
corresponds to subsets of size at most $b$. We give a proof for
arbitrary bounded target sets to clarify the role of local tests.

\begin{lemma}[Euclidean radii]\label{lem:radius}
For every nonempty bounded $D\subseteq\RR^d$, $d\ge1$, put
$b=\min\{k,d+1\}$. Then
\[
             \rad(D)\le\sqrt{\frac{db}{(d+1)(b-1)}}\,r_k(D).
\]
A regular $d$-simplex attains equality.
\end{lemma}
\begin{proof}
For finite $D$ translate a smallest enclosing ball to the origin,
and write $R$ for its radius. The center lies in the convex hull of
the contact points, since strict separation would allow a small move
reducing every active distance. By Carath\'eodory's theorem at most
$d+1$ such points suffice. Their radius is still $R$, as averaging
squared distances with the convex weights shows.

In a supporting family of size $s>k$, delete a point of weight
$\lambda\le 1/s$. The remaining weights, renormalized, have mean $u$
of norm $\lambda R/(1-\lambda)\le R/(s-1)$. Their variance bounds the
new squared radius from below by
$R^2-\|u\|^2\ge R^2s(s-2)/(s-1)^2$.
Recompute a supporting family after each deletion. Points outside it
can be discarded with no loss. Skipping a support size only removes
a factor less than one. The full product from $s$
down to $k+1$ is $s(k-1)/(k(s-1))$. This proves the inequality, with
no loss if the initial support has at most $k$ members.

For arbitrary bounded $D$, a radius sufficient for all finite subsets
suffices for $D$ by compactness of one of the closed balls of possible
centers. For sharpness, any $j$ vertices of a regular simplex of side
one have radius $\sqrt{(j-1)/(2j)}$ about their mean.
\end{proof}

\lead{Selecting noiseless observations}
Suppose a finite set of labels gives deterministic readings $f_j(x)$
and a design must select labels in advance. For each nonempty set $S$ of at most
$k$ candidates with $\rad(T(S))>\delta$, form
$D_S=\{j:f_j\text{ is nonconstant on }S\}$. Any design of infimal
error at most $\delta$ must meet every $D_S$, since otherwise a whole
bad set has one record. Conversely, hitting all these sets guarantees
$r_k\le\delta$ in each fiber, by choosing a representative for each
target value. In $\RR^d$ Lemma~\ref{lem:radius} therefore bounds the
achieved error by $\delta\sqrt{db/((d+1)(b-1))}$. The image of each nonempty fiber
is bounded by the pair tests and admits a minimizing center. For $k\ge d+1$ the
test is exact. If there are $M\ge1$ distinct nonempty supports and no
empty support, let $\gamma$ be the maximum, over distributions on
labels, of the least support mass. A hitting set has size at least
$1/\gamma$, by using its uniform distribution. Conversely,
$\lceil(1+\log M)/\gamma\rceil$ independent draws from an optimizing
distribution suffice with positive probability, since the probability
of missing any support is at most $M\exp(-1-\log M)$.

\subsection{Translates of a convex body}
Let $C$ be a compact convex set with nonempty interior in $\RR^d$,
$d\ge1$. Write $h(C)$ for the Helly number of its translates.
This is one plus the Helly dimension in the convention of Kincses
\cite{kincses}. We have $2\le h(C)\le d+1$ by disjoint translations,
Helly's theorem and compactness. We now allow every translation
vector as a coordinate value.

\begin{theorem}[Exact cost for translates]\label{thm:translate}
Let $X=Y=Z=\RR^d$ and $H(x)=A(x)=x+C$. Then
\[
                   Q_n(e)=F_n(e)=n\bigl(h(C)e+1\bigr).
\]
No central symmetry of $C$ is required.
\end{theorem}
\begin{proof}
Translating the body once just reindexes the family, so take
$0\in\operatorname{int}C$. Choose a minimal empty family
$x_i+C$, $1\le i\le h=h(C)$, and points
$y_i\in\bigcap_{j\ne i}(x_j+C)$. Let
\[
    \rho=\min\{r\ge0:\ \bigcap_{j=1}^{h}(x_j+rC)\ne\varnothing\}.
\]
The minimum is finite since $C$ contains a neighborhood of zero, and
is attained by compactness, taking a convergent subsequence of centers
at bounded radii. Thus $\rho>1$. Fix a center $z$ at $\rho$.
For $0<\lambda<1$ put
\[
    s=(1-\lambda)\rho+\lambda,\qquad
    u_i=(1-\lambda)z+\lambda y_i .
\]
For $j\ne i$, convexity gives $u_i-x_j\in sC$. Also $u_i-z\in sC$
for all $i$ if $\lambda$ is sufficiently small, since $u_i\to z$ and
$s>1$. The translates $x_j+sC$ still have empty total intersection
because $s<\rho$. Dividing by $s$, we obtain a largest minimal
conflict at the original scale with reports $u_i/s$ and reference
value $z/s$. This proves \eqref{eq:anchor} for a possibly different
family of translates and the claim follows from Theorem~\ref{thm:two}.
\end{proof}

\begin{corollary}[Norm balls]\label{cor:balls}
For Euclidean reports of error at most $\delta>0$ and the same output
tolerance, the exact count is $n((d+1)e+1)$. For the maximum norm it
is $n(2e+1)$ in every dimension.
\end{corollary}
\begin{proof}
For Euclidean balls a regular $d$-simplex can be scaled so that every
facet fits in a ball of radius $\delta$ but the whole simplex does not,
by the radii in Lemma~\ref{lem:radius}. Thus $h=d+1$. For boxes,
pairwise intersection implies common intersection by looking at each
coordinate interval separately, so $h=2$.
\end{proof}

The restriction to positive tolerance matters. At zero tolerance
$H(x)=A(x)=\{x\}$, so \eqref{eq:anchor} fails and $Q_n(e)=n(e+1)+e$
on any space with at least two points. At positive tolerance in an
infinite-dimensional Hilbert space, regular simplices of arbitrarily
large dimension give unbounded finite minimal conflicts. Orthogonal
projection onto the affine span cannot increase any distance to a
vertex. Thus even one alteration prevents any uniform finite guarantee
at the original tolerance.

\section{Computing the optimal cost from the conflicts}\label{sec:packing}
Let $X$ and $Y$ be finite and suppose all honest fibers $U_y$ are
compatible. The answer space may be infinite. We take the minimal
conflicts $\CC$ as given. For $S\in\CC$ define the packing constraints
\begin{equation}\label{eq:packing}
 {\cal P}_S(e)=
 \left\{b\in\NN^Y:\ \sum_{y\notin H(x)} b_y\le e\quad(x\in S)\right\}.
\end{equation}
Every report is charged to at least one member of $S$, so each
feasible vector has sum at most $|S|e$.

\begin{proposition}[Weighted packing]\label{prop:pack}
One has
\begin{align}
 F_n(e)&=n\left(1+\max_{S\in\CC,\ b\in{\cal P}_S(e)}\sum_y b_y\right),\\
 Q_n(e)&=n+\max_{\substack{S\in\CC,\ x_*\in X\\ b\in{\cal P}_S(e)}}
       \left(n\sum_{y\in H(x_*)} b_y+\sum_{y\notin H(x_*)}b_y\right).
 \label{eq:weighted}
\end{align}
\end{proposition}
\begin{proof}
A word with counts $b_y$ is bad if and only if \eqref{eq:packing}
holds for some $S$. Every such vector can be put in an arbitrary order.
Maximizing the number of honest letters over $x_*$ gives $k(w)$.
Now apply Theorem~\ref{thm:product}.
\end{proof}

There is one integer variable per reply, irrespective of $n$.
Computing the conflicts themselves may be difficult. The formula
separates that task from the scheduling problem.

\begin{example}[The optimizing conflict can change with $n$]\label{ex:switch}
Take disjoint candidate sets $S$ of size three and $T=\mathbb Z/7\mathbb Z$,
and one extra candidate $*$. An output is a pair in $S\times T$.
A candidate in $S$ forbids its own value in the first position, and
a candidate in $T$ forbids its value in the second. The extra candidate
accepts every answer. The only minimal conflicts are $S,T$.

Use disjoint report alphabets indexed by $S$ and $T$.
A report indexed by $s\in S$ is honest for $S\setminus\{s\}$ only.
A report indexed by $t\in T$ is honest for $*$ and for
$T\setminus\{t,t+1,t+2\}$ only, with addition modulo seven.
Take $e=3$.
For a word keeping $S$ viable, the length is at most nine.
A candidate in $S$ can accept at most six letters, since each of its
honest letters charges one of the other two members. An outside
candidate can accept at most three, since each outside letter
charges every member of $S$. Three copies of each $S$-letter attain
length nine and honest count six. For $T$, each letter charges at least
three of its seven members, so the length is at most seven. Using every
$T$-letter once attains seven, all honest for $*$. Hence
\[
             F_n(3)=10n,\qquad Q_n(3)=n+\max\{6n+3,7n\}.
\]
The longer bad word controls $n=1,2$. The two terms tie at $n=3$,
and the shorter word controls $n\ge4$.

Now finish one coordinate before starting the next. This order can
cost $8n+2$ calls. On each of the first $n-1$ coordinates give all
seven $T$-letters and then repeat one. Each record uses no errors
for $*$, and the coordinate first resolves on call eight. On the last
coordinate give three copies of each $S$-letter and then a tenth letter
honest for some member of $S$. This needs only three errors for that
member. Conversely, any coordinate receiving a ninth call had a bad
eight-letter prefix. Such a prefix can keep only $S$ among the two
conflicts, so at most six letters were honest for one value. It costs
at least two errors. Only one coordinate can do this, and none can
need more than ten calls. Thus the sequential worst case is exactly
$8n+2$, strictly above $Q_n(3)$ for $n>1$.
\end{example}

\subsection{Dependence on the error budget}
For fixed $n$, relax the integer variables in \eqref{eq:packing}
to nonnegative real variables and set $e=1$. Let $\lambda_n$ be the
maximum of the weighted objective in \eqref{eq:weighted} over this
relaxation, including the choices of $S,x_*$. Let $\mu$ denote the
corresponding unweighted maximum.

\begin{proposition}\label{prop:period}
The numbers $\lambda_n,\mu$ are rational. Each difference
\[
       Q_n(e)-n-e\lambda_n,\qquad
       F_n(e)-n-ne\mu
\]
is bounded and eventually periodic in the integer $e$.
\end{proposition}
\begin{proof}
Each continuous problem has finitely many choices of bounded rational
polytopes. Fix a choice attaining the best slope $\lambda_n$ and a
rational optimizer $b^*$. Scaling gives an upper bound $e\lambda_n$ on
$Q_n(e)-n$. Rounding $eb^*$ down preserves feasibility and loses at
most $n|Y|$ in the objective.

For each fixed choice $S,x_*$ let $g(e)$ be its integer optimum and
$\lambda$ its real slope. If $\lambda<\lambda_n$ this choice is
eventually dominated. For an optimal choice of slope take $q\ge1$ so
that its own rational optimizer at budget one becomes integral on
multiplication by $q$. Adding this vector to a solution gives
$g(e+q)\ge g(e)+q\lambda_n$. Along each residue class the difference
$g(e)-e\lambda_n$ is nondecreasing, bounded above by zero, and changes
in integer steps. It eventually stabilizes. Take a common multiple of
the periods for the finitely many optimal choices and maximize.
The unweighted case is identical.
\end{proof}

\section{Several observation types}\label{sec:menu}
We now ask which conclusions survive when the observer has a choice of
tests on the same object. Let $X$ be finite, with the same conventions
on acceptable answers. A query of type $j\in\{1,\ldots,s\}$ has finite
alphabet $Y_j$ and nonempty honest set $H_j(x)\subseteq Y_j$.
Each query costs one and at most $e$ replies may fall outside their
honest sets. Denote the optimal fixed and adaptive costs by $F(e),Q(e)$.
The coordinate model on a finite product is a special case, with the
tuple viewed as one object. For general tests there is no prescribed
product structure.

Assume $\CC\ne\varnothing$. Finite cost is equivalent to requiring
\begin{equation}\label{eq:separate}
           \forall S\in\CC\quad \exists j\quad
                     \bigcap_{x\in S}H_j(x)=\varnothing .
\end{equation}
Indeed, failure allows the adversary to keep $S$ viable forever with
honest replies. Conversely, for each $S$ repeat such a query $|S|e+1$
times. The sum of losses on $S$ forces at least one member out.
We assume \eqref{eq:separate} throughout this section.

\subsection{Fixed designs and the cost of rounding}
For a fixed design let $v_j$ be its multiplicities. A conflict $S$ can
survive jointly if and only if there are nonnegative integers $b_{ja}$
such that
\begin{equation}\label{eq:hist}
  \sum_{a\in Y_j}b_{ja}=v_j\quad(1\le j\le s),\qquad
  \sum_{j=1}^s\sum_{a\notin H_j(x)} b_{ja}\le e\quad(x\in S).
\end{equation}
Here $a$ ranges over $Y_j$. Any such histograms can be placed in the
slots of their query types. Each candidate can account for the same
record using its own exceptional positions. Grouping equal position
types in distance constraints also occurs in integer formulations of
string problems \cite[proof of Theorem~19]{knop}. The design wins
precisely when \eqref{eq:hist} is infeasible for every $S\in\CC$.

For real $v\ge0$ let $R_S(v)$ be the minimum possible largest loss
on $S$ when the counts in \eqref{eq:hist} are nonnegative reals subject
only to the prescribed row sums. With $\Delta(S)$ the probability simplex on $S$, set
$U_{ja}=\{x\in X:a\in H_j(x)\}$. Then
\begin{equation}\label{eq:rho}
 R_S(v)=\max_{\pi\in\Delta(S)}
  \sum_j v_j\left(1-\max_{a\in Y_j}\pi(S\cap U_{ja})\right).
\end{equation}
To see this, express the maximum loss as the maximum expected loss over
$\pi$. Normalize each positive row of the histogram to a probability
vector. Finite minimax interchanges the minimum over these vectors with
the maximum over $\pi$. For fixed $\pi$, each row can be concentrated on
a reply maximizing its honest mass. Rows of mass zero contribute nothing.

Write $b_j=|Y_j|$ and define
\[
 D=\min\left\{\sum_j v_j:v\ge0,\ R_S(v)\ge1\ (S\in\CC)\right\},
 \qquad K=\sum_j\frac{\lfloor b_j^2/4\rfloor}{b_j}.
\]
\begin{theorem}[Fixed-design slope]\label{thm:slope}
The value $D$ is the minimum of finitely many rational linear program
values. For every integer $e\ge0$,
\begin{equation}\label{eq:slope}
       \max\{0,e+1-K\}D\ \le\ F(e)\ \le\ eD+s .
\end{equation}
The difference $F(e)-eD$ is eventually periodic. For deterministic
reports, meaning that each $H_j(x)$ is a singleton, the lower bound
also holds with $K$ replaced by $s$.
\end{theorem}

\begin{proof}
For each $S$ use the polytope of $(\pi,u)$ with $\pi\in\Delta(S)$ and
$1\ge u_j\ge \pi(S\cap U_{ja})$ for all $j,a$. In \eqref{eq:rho}
maximize $\sum_jv_j(1-u_j)$ at a vertex. Choosing one witnessing
vertex for each $S$ gives a linear program. The union of these feasible
regions gives exactly the constraints for $D$. Feasibility follows by
using mass $|S|$ on a separating query for each minimal conflict, and a minimum
exists by boundedness of cost sublevel sets.

For the lower bound take integer $v$ and a minimizing real histogram
for $S$. In a row of length $b$ round all entries down, then add one to
the $t$ entries of largest fractional part, where $t$ is the sum of the
fractional parts. The row sum is preserved. The sum of the largest $t$
fractions is at least $t^2/b$. Thus the total positive rounding error is
at most $t-t^2/b\le\lfloor b^2/4\rfloor/b$. The increase on \emph{any}
subset of the row, in particular the dishonest symbols for any candidate,
is at most this amount. Hence if $R_S(v)+K<e+1$, all resulting integer
losses on $S$ are at most $e$. A winning $v$ must satisfy
$R_S(v)\ge e+1-K$ for each $S$. Positive homogeneity proves the bound
when this factor is positive. With deterministic reports the loss in
each row is the row sum minus a single count, so the increase is less
than one per row.

For the upper bound take an optimizer $v^*$ and round each coordinate
of $(e+\eta)v^*$ upward for $\eta>0$. By monotonicity and homogeneity
all the $R_S$ are strictly above $e$, even with fractional replies.
The integer design wins and costs at most $(e+\eta)D+s$. Let $\eta$
decrease to zero.

Finally, the graph of $F$ is definable in Presburger arithmetic.
For a proposed total, require integer multiplicities of that sum, exclude
\eqref{eq:hist} for each minimal conflict and exclude every smaller winning
total. Write $D=p/q$ with positive integers $p,q$. By \eqref{eq:slope}
the integer $qF(e)-pe$ takes only finitely many values. The set of
budgets giving each value is a unary Presburger set, hence ultimately
periodic by semilinearity \cite{gs}. Taking a common period proves
the assertion.
\end{proof}

\begin{example}[A sharp row correction]\label{ex:round}
Take a single query on $b$ symbols. Candidates are all $k$-subsets
of the alphabet, $1\le k<b$, and the honest reports for a candidate
are the elements of its subset. Set $A(x)=X\setminus\{x\}$, so the
only minimal conflict is $X$. Put $d=b-k$. The largest loss is the sum
of the $d$ largest counts in the reply histogram. At total mass one its
least value is $d/b$, giving $D=b/d$. At integer length $ub+r$,
$0\le r<b$, the least value is $ud+\min\{r,d\}$. Indeed, moving one
unit from a maximum count to a minimum count when their difference
is at least two cannot increase the largest $d$-term sum. Repetition
leads to balanced counts. The first length with minimum loss greater
than $e$ is therefore
\[
                  Q(e)=F(e)=e+1+k\lfloor e/d\rfloor.
\]
With $k=\lfloor b/2\rfloor$ and $e=d-1$ the lower bound in
\eqref{eq:slope} is exact. For $b=6,k=3,e=2$ it gives three calls.
Using the deterministic correction $s=1$ would incorrectly give four.
\end{example}

\subsection{Adaptive queries at large budgets}
For a real budget $B\ge0$, allow the observer to request any mass $t>0$
of one query type, paying $t$. The response is a nonnegative histogram
of total mass $t$. Each candidate pays the mass outside its honest set.
Only records retaining at least one candidate of total loss at most
$B$ are allowed. A strategy wins when the surviving candidates are
compatible. Let $V(B)$ be the infimum of worst-case cost over winning
strategies with a uniform finite bound on their number of turns.
Condition~\eqref{eq:separate} ensures finiteness by taking mass greater
than $|S|B$ on a separating type for every minimal conflict.

\begin{theorem}[Comparison with divisible observations]\label{thm:continuous}
Writing $R=\sum_j(b_j-1)$, one has
\[
                  eV(1)-R\le Q(e)\le eV(1)+s .
\]
If $\CC=\{S\}$ then $V(1)=D=1/\max_j R_S(\mathbf e_j)$, where
$\mathbf e_j$ is a unit vector. In particular, with deterministic
reports and $a$ the largest number of distinct replies on $S$ in one
query, $V(1)=a/(a-1)$.
\end{theorem}
\begin{proof}
Scaling every request and response gives $V(B)=BV(1)$ for $B>0$.
At zero any positive mass on each separating type suffices, giving
$V(0)=0$ as an infimum.

Simulate a divisible strategy at budget $e$ by discrete calls.
Keep unused mass for each reply of each type. To fulfill a request,
use mass of that type already in storage and obtain further unit replies
until the requested mass is available. Pass exactly that amount to the
strategy, breaking ties in a fixed order. Each type has less than one
unit left after a completed request. Every actual survivor remains
viable in the simulation, since only consumed mass is charged there.
The simulated answer is valid and the excess cost is at most $s$.
Taking the infimum proves the upper bound.

In the reverse direction simulate a discrete strategy using mass-one
requests with divisible replies. To supply a requested symbol of type
$j$, spend a unit from any entry of its stored histogram of size at least
one. If none exists, request another unit of that type and repeat.
The total stored for the type is integral. Just before a further request
it is at most $b_j-1$ since all entries are below one. Hence at most
$b_j$ requests suffice per simulated call, and after emitting a symbol
at most $b_j-1$ units remain. The same inclusion of survivors holds.
The turn bound is finite and the total excess cost is at most $R$.

For a single minimal conflict put $\rho=\max_j R_S(\mathbf e_j)>0$.
As long as the cumulative cost including the next request is at most
$1/\rho$, the adversary uses a minimizing unit histogram for that type
scaled to the requested mass. Each member of $S$ pays at most $\rho$
per unit. All remain viable at budget one, even at equality. A request
that crosses the threshold can be answered honestly for a surviving
member, and its cost already exceeds $1/\rho$.
Conversely any mass strictly above $1/\rho$ on a maximizing type
eliminates at least one member of $S$. Thus $V(1)=1/\rho$ is an
infimum. The fixed fractional constraint $R_S(v)\ge1$ allows equality.
By \eqref{eq:rho}, $R_S(v)\le\rho\sum_j v_j$, and mass $1/\rho$ on a
maximizing type attains the minimum $D=1/\rho$. In the deterministic case
a minimizing unit histogram for each type distributes mass uniformly
over the distinct replies on $S$, giving $\rho=1-1/a$.
\end{proof}

\lead{The two slopes can differ}
For the bit problem with $n>1$, take each coordinate as a query type
on the single object in $\{0,1\}^n$. The exact costs in
\cite{dgw}, or Theorem~\ref{thm:two}, give $D=2n$ and $V(1)=n+1$
upon division by $e$ and passage to the limit. Equal slopes, in
turn, need not imply equal costs.

\begin{example}[An exact saving despite equal slopes]\label{ex:cut}
Let $X=\{1,2,3,4\}$, $A(x)=X\setminus\{x\}$, and allow the three
binary tests $\ind_{\{x\le j\}}$, $1\le j\le3$. For every $e\ge1$,
\[
                         F(e)=2e+1,\qquad Q(e)=2e .
\]
For any fixed list of $2e$ calls, sort the slots by increasing cut
and assign alternating replies $0,1,0,1,\ldots$ in that order. Every
truthful string in this order is a zero prefix and a one suffix, so
has at most $e$ mismatches. In fact a zero prefix of length $p$ gives
$\lfloor p/2\rfloor$ errors there and $e-\lceil p/2\rceil$ in the
remaining one suffix. Shorter lists can be padded. Repeating
any cut $2e+1$ times suffices.

Adaptively repeat the middle cut until one reply has occurred $e$
times, using at most $2e-1$ calls. Both candidates on the opposite
side have now spent $e$ errors. Split that pair once to eliminate
one member. For the lower bound the adversary alternates the replies
separately at each cut, starting with $0$ at cut one and $1$ at cut
three. At length $2e-1$ one or three cuts have an unpaired reply.
Each completed pair charges one to every candidate. In the three-cut
case no candidate disagrees with both unpaired endpoint replies, so
the unpaired replies cost at most two more. In either case all four
candidates remain viable. The same holds at every shorter prefix.
\end{example}

\section{Scope and finite checks}
The product formula relies on unrestricted tuples, independent
admissibility of each honest reply and a shared budget of unit losses.
It does not require probabilistic independence. For general tests
the periodicity argument in Section~\ref{sec:menu} applies only to
fixed lists.

The source includes a Python program comparing four calculations.
It evaluates Theorem~\ref{thm:product} by enumerating single-coordinate
multisets. Separately, it tracks the full tuples still possible at each
budget $0,\ldots,e$. In this representation it searches fixed schedules
in order of length, computes the adaptive value by minimax, and maximizes
over every choice of a tied coordinate in the proposed strategy. For
the fixed search, permuting slots or relabeling coordinates preserves
the value. In minimax a query allowing an unchanged state can be
discarded since the adversary can waste that call. Every other branch
strictly increases the sum of tuple losses capped at $e+1$.

On three labeled values, use every nonempty antichain of sets of
size at least two as the minimal conflicts. For each, use all covers by
distinct nonempty compatible honest fibers. Maximal compatible subsets
serve as answers accepted by their members. This gives 112 instances,
each tested for $1\le n\le3$ and $0\le e\le2$. On four labeled values
use each of the 113 nontrivial antichains, taking maximal compatible
subsets as both answers and honest fibers, with $n=2$ and $e=1$.
In all 1,121 games the fixed and adaptive values matched the formulas
and even the worst tie choices attained the adaptive optimum.
The table distinguishes the two test populations. A saving means
$Q_n(e)<F_n(e)$. For four values $n=2$ and $e=1$, so the saving,
when positive, is exactly one call.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Values and report families & Instances & Games & No saving & Saving\\
\midrule
Three, all compatible covers & 112 & 1,008 & 754 & 254\\
Four, maximal faces          & 113 & 113   & 53  & 60\\
\bottomrule
\end{tabular}
\end{center}
The program also checks both rows of Example~\ref{ex:omit} by local
enumeration, the change of maximizing conflict in Example~\ref{ex:switch}
for $1\le n\le6$, the balanced counts of Example~\ref{ex:round} for
$2\le b\le7$ and lengths through 12, and both costs in
Example~\ref{ex:cut} for $1\le e\le8$.

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup\small\setlength{\bibsep}{4pt}

\endgroup
\end{document}